\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,margin=28mm,headheight=15pt,headsep=14pt,footskip=26pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,graphicx}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Hurwitz generation of unitary groups in dimensions nineteen and twenty-three in characteristic two},pdfauthor={Li Haoye}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\newcommand{\SU}{\mathrm{SU}}
\newcommand{\PSU}{\mathrm{PSU}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\F}{\mathbb F}
\newcommand{\End}{\operatorname{End}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\bP}{\mathbb P}
\newcommand{\cO}{\mathcal O}
\newcommand{\cL}{\mathcal L}

\allowdisplaybreaks[2]
\begin{document}
\title[Hurwitz generation in degrees 19 and 23]{Hurwitz generation of unitary groups in dimensions nineteen and twenty-three in characteristic two}
\author{Li Haoye}
\date{}
\subjclass[2020]{Primary 20D06, 20F05; Secondary 20C33, 14H60}
\keywords{Hurwitz group, special unitary group, determinantal representation, central lift, Hall polynomial}
\begin{abstract}
Let \(q=2^f\) and \(n\in\{19,23\}\). The special unitary group \(\SU_n(q)\) and its simple quotient are Hurwitz precisely when \(f\equiv3\pmod6\). This corrects two entries of Vincent and Zalesski's table of exclusions. In degree nineteen a plane nonic gives a pair of mutually adjoint matrices. Recovering its coefficients from the generators determines their field of definition. For \(f\equiv9\pmod{18}\), each ordered Hurwitz generating pair in \(\PSU_{19}(q)\) lifts uniquely to a pair \((X,Y)\) with \(X^2=(XY)^7=I\). As the projective pair varies, \(Y^3\) runs through the nineteen central elements. The pair lifts strictly if and only if this value is the identity. In degree twenty-three we invert unitary masses at the actual Jordan types and bound the contributions of reducible and proper subfield images. A single choice of local classes gives at least \(15\,424\,826\) generating orbits under the full unitary group for \(q=8\). Examples for \(q=512\) distinguish the local data of an irreducible pair from its field of definition.
\end{abstract}
\maketitle
\section{The two degrees}\label{sec:intro}
A nontrivial group is Hurwitz if it is generated by an ordered pair whose elements have orders two and three and whose product has order seven. For a simple classical group there are two distinct existence questions. A generating pair downstairs may lift to generators whose powers are central scalars. Can we prescribe the powers? Even when the answer at the identity is positive, the other scalars can distinguish pairs in the same simple group.

Let \(q=2^f\), \(f\ge1\), \(k=\F_q\), \(K=\F_{q^2}\). We use columns, \(\bar x=x^q\), \(A^*=\bar A^{\mathsf t}\), and Hermitian forms linear in the second argument. Write \(U_n(q)\) for the full isometry group of a nondegenerate Hermitian form over \(K/k\), and set
\[S_n=\mathrm{SU}_n(q),\quad Z_n=Z(S_n),\quad G_n=S_n/Z_n=\mathrm{PSU}_n(q).\]
A Hurwitz generating pair in \(S_n\) will be called strict and one in \(G_n\) projective. We use \(P=XY\) for the forward product, hence \(X,Y,P^{-1}\) for the product-one triple.

\begin{theorem}\label{thm:main}
For \(n=19,23\),
\[
S_n\text{ is Hurwitz}\quad\Longleftrightarrow\quad f\equiv3\pmod6
\quad\Longleftrightarrow\quad G_n\text{ is Hurwitz}.
\]
In both degrees the first positive parameter is \(q=8\).
\end{theorem}
\begin{theorem}\label{thm:lift}
If \(n=19\) and \(f\equiv9\pmod{18}\), every ordered projective pair has a unique lift with \(X^2=P^7=I\). It generates \(S_{19}\). As the ordered projective generating pair varies, \(Y^3\) takes every value in the centre of order nineteen. A given projective pair admits a strict lift exactly when this value is the identity.
\end{theorem}
\begin{theorem}\label{thm:mass}
For \(f\equiv3\pmod6\) there are strict pairs with the local data in Table~\ref{tab:local}. For \(q=8\) the second row alone gives at least \(15\,424\,826\) simultaneous conjugacy classes of generating pairs under \(U_{23}(8)\).
\end{theorem}
\begin{table}[ht]
\caption{Jordan columns and root multiplicities}\label{tab:local}
\centering
\begin{tabular}{c|ccc}
\(n\)&columns of \(X\)&multiplicities of \(Y\)&multiplicities of \(P\)\\\hline
19&\(10,9\)&\(6,5,8\)&\(3,2,3,3,3,3,2\)\\
23&\(12,11\)&\(8,6,9\)&\(3,3,3,4,4,3,3\)
\end{tabular}
\end{table}
In each semisimple row we order the roots by powers of a primitive root, starting at zero. Section~\ref{sec:nonic} specifies the roots in degree nineteen. The columns of the involution count blocks of size at least one and at least two. Thus the second column equals \(\rk(X-I)\). In both rows the nontrivial cube roots have different multiplicities.

\subsection{The precise correction}
Vincent and Zalesski \cite[Theorem 1.3, p.~22, and Table 2, p.~24]{VZ} include 19 and 23 in the unitary column (column three) of the last row, \(q=2^{6k+3}\). The strict pairs contradict the non-generation assertion in the first sentence of that theorem for these entries. The representation assertion in its second paragraph is separate. In their notation
\[H_{237}=\langle x,y\mid x^2=y^3=(xy)^7\rangle.\]
We understand the symmetric form in the nonzero sense of \cite[Lemma 5.6, p.~56]{VZ}. Both rows give absolutely irreducible unitary representations of this group. Any nonzero invariant bilinear form would be nondegenerate by irreducibility and would identify the representation with its dual. The spectrum of \(Y\) would then be invariant under inversion. The two unequal multiplicities disprove this and hence also the claimed existence of a symmetric bilinear form. The invariant Hermitian form is sesquilinear.

In the notation following \cite[Definition 5.3, p.~54]{VZ}, \(s(A)\) counts units modulo the order of \(A\) whose power maps preserve its spectrum with multiplicities. This condition concerns a single operator. In degree nineteen the multiplicities five and eight give \(s(Y)=1\). The only nonzero exponents of multiplicity two in the last column are \(1,6\). Their stabilizer consists of \(1,-1\), so the symmetry type is \((1,2)\).
For these \(q\), the unitary column of \cite[Table 4, p.~57]{VZ} refers to \(N_2(1,2)\), the set on p.~55 of dimensions lacking admissible multiplicities with the required symmetries. In degree twenty-three the multiplicities six and nine also force \(s(Y)=1\), and the two exponents of multiplicity four are \(\pm3\), with stabilizer \(\{1,-1\}\). Thus both rows have type \((1,2)\). Lemma 5.5(14) on p.~56 gives only \(12,16,17,18\) as possible members of \(N_2(1,2)\). Neither of our degrees occurs in that list. The continuation of Table D-1 on p.~71 includes our first row. Passing such tests gives only necessary conditions. One entry of degree twenty-three in Table D-2 on that page starts with \(11,10\), which sum to twenty-one. We derive the second row and prove existence independently. Our correction concerns just the indicated two degrees and parameters.

\subsection{Centres and proof strategy}
By \cite[Proposition 5.1 and Theorem 5.5]{Ca},
\[Z_n=\{uI:u^n=u^{q+1}=1\},\qquad |S_n|=q^{n(n-1)/2}\prod_{i=2}^n(q^i-(-1)^i).\]
The order of two modulo nineteen is eighteen since \(2^9\equiv-1\) and \(2^6\equiv7\). Its order modulo twenty-three is eleven since \(2^{11}-1=23\cdot89\). Thus the only nontrivial centre is the one in Theorem~\ref{thm:lift}. In particular all the proposed negative cases can be tested directly on the natural module. Strict pairs project with all three orders unchanged, since if one becomes trivial then coprimality forces the other two to become trivial as well.

The distinction between the fixed field and the matrix field matters already at the first examples. At \(q=8\) the matrices are over \(\F_{64}\) and both centres are trivial. Taking \(64\) as the fixed field order instead gives two negative cases. At \(q=512\) the centre in degree nineteen has order nineteen. Section~\ref{sec:three} gives three pairs over the same matrix field. Two generate with different central values. Two have identical local data and generate different groups.

Sections~\ref{sec:neg} and \ref{sec:rec} establish the exclusions and a common recognition lemma. In degree nineteen we construct a determinantal representation and recover its coefficient field from the same ordered pair. In degree twenty-three we count solutions and prove that proper images cannot exhaust the absolutely irreducible classes. Indeed some such images survive for \(q=512\).

\section{Fixed spaces and the excluded exponents}\label{sec:neg}
Suppose \(f\not\equiv3\pmod6\). We can assume a strict pair generates \(G=S_n\). Write \(d_W(T)=\dim\ker(T-I)\) on a module \(W\) over the algebraic closure. Scott's inequality \cite[Theorem 2.1, p.~27]{VZ} gives
\[d_W(X)+d_W(Y)+d_W(P^{-1})\le\dim W+\dim W^G+\dim(W^*)^G.\]
Indeed map the external sum of the images of the three difference operators to \(W\) by \((a,b,c)\mapsto a+Xb+Pc\). Its image has annihilator \((W^*)^G\) and its kernel contains all triples of differences applied to the same vector.

The determinant-one diagonal subgroup of norm-one entries separates coordinates and all permutation matrices belong to \(G\). Thus the natural module \(V\) is absolutely irreducible. On \(\End V\) the bound is \(n^2+2\) by Schur's lemma and trace duality. On \(\bigwedge^2 V\) it is \(\binom n2\), since an invariant alternating form on \(V\) or its dual must vanish in odd dimension. Denote the two fixed dimensions by \(E(T)\) and \(L(T)\). Both are unchanged by inversion. For a semisimple operator they count respectively the sum of squared multiplicities and the unordered pairs of basis vectors with reciprocal eigenvalues. Unitary root multiplicities are invariant under \(\lambda\mapsto\lambda^{-q}\).

\subsection{Degree nineteen}
Put \(r=\rk(X-I)\). Intertwiners between two Jordan blocks at the same root have dimension the shorter length. Thus \(E(X)=(19-r)^2+r^2\ge181\). Write the blocks of size two as transpositions and put \(t=19-2r\). On unordered pairs the number of fixed basis elements is \(r+\binom t2=9+(t-1)^2/2\). All others come in pairs, giving \(L(X)\ge90\).

If \(f\) is even, the two nonidentity cube roots have equal multiplicity \(b\). Since \((-q)^3\equiv-1\bmod7\), the seventh roots have multiplicity \(a\) at one and \(u_i\) at both members of each inverse pair. Hence
\[\begin{aligned}L(Y)&=\binom{19-2b}2+b^2=171-37b+3b^2\ge57,\\ L(P)&=\binom a2+\sum_i u_i^2\ge\binom a2+\frac{(19-a)^2}{12}>24.\end{aligned}\]
The first minimum is integral and \(2\sum u_i=19-a\). The sum is at least \(90+57+25>171\).

If \(f\) is odd and prime to three, the six nonidentity seventh roots have a common multiplicity \(b\le3\). For \(b\le2\) we have \(E(P)\ge73\), whereas \(E(Y)\ge121\), violating the endomorphism bound. For \(b=3\), \(E(P)=55\), \(L(P)=27\). Writing the cube root multiplicities as \(a,c,d\), we have \(S=a^2+c^2+d^2\le127\). It is odd and cannot be seven modulo eight, so \(S\le125\). Now
\[2L(Y)=a(a-1)+2cd=361+3a^2-39a-S\ge361-126-125=110.\]
Again \(90+55+27>171\).

\subsection{Degree twenty-three}
Let \(h\) be the number of blocks of size two, and \(u,w\) the multiplicities of one in \(Y,P\). The natural module gives \(u+w\le h\le11\). The other two bounds are 531 and 253. Counting orbits on unordered pairs yields
\[\dim(\bigwedge^2V)^X=\frac{253+h+\binom{23-2h}{2}}2\ge132.\]
The action of \(-q\) on seventh roots always generates a group containing inversion. With \(c_i\) the three pair multiplicities we obtain
\[
 L(P)=\binom w2+\sum_i c_i^2\ge\binom w2+(23-w)^2/12,
 \qquad L(P)\ge37.
\]
For even \(f\), \(L(Y)\ge\lceil\binom u2+(23-u)^2/4\rceil\ge85\), giving at least 254 in total.
When \(f\equiv1,5\pmod6\) the six nontrivial seventh roots form one orbit, whence \(w\ge5,\ u\le6\). We have \(E(X)\ge265,\ E(P)\ge79\). The two other multiplicities \(a,b\) of \(Y\) obey
\[a+b=23-u,\qquad a\equiv b\pmod3,\qquad u^2+a^2+b^2\le187.\]
For \(u\le4\) the last left side is at least \(16+19^2/2>187\). The triples left are \((5,9,9),(6,7,10),(6,10,7)\), with \(L(Y)=91,85,85\) respectively. This is the same contradiction. For \(f\equiv3\pmod6\) the three inverse pairs can have different multiplicities.

\section{Recognizing the natural image}\label{sec:rec}
\begin{lemma}\label{lem:rec}
Let \(f\equiv3\pmod6,\ n\in\{19,23\}\). Suppose \(X,Y\in S_n\) satisfy
\[X^2=P^7=I,\quad Y^3=uI\in Z_n,\quad P=XY.\]
If \(H=\langle X,Y\rangle\) acts absolutely irreducibly and its natural module is not self-dual, then over the algebraic closure \(H\) is conjugate to the natural \(\SU_n(2^j)\) for some \(j\mid f\). If every simultaneous field of definition contains \(K\), then \(H=S_n\). For the second row of Table~\ref{tab:local}, \(3\mid j\).
\end{lemma}
\begin{proof}
In the abelianization the order of \(P\) divides both seven and \(2\cdot57\). The images of \(X,Y\) are then mutual inverses of coprime orders, so \(H\) is perfect. A nontrivial block system in prime degree would consist of \(n\) lines permuted transitively. On the lines central scalars act trivially. The index of a permutation is the number of points less the number of cycles, counting fixed points. The upper bounds on the three indices are
\[
\begin{array}{c|rrr|c|c}
 n&2&3&7&\text{sum}&2n-2\\\hline
19&9&12&12&33&36\\
23&10&14&18&42&44
\end{array}
\]
For degree twenty-three use also the even sign. Write the three permutations successively as shortest products of transpositions. The graph of their edges is connected. At least \(n-1\) steps join previously distinct components and hence merge cycles. Returning to the identity requires as many splits. The last column is therefore a lower bound, proving primitivity.

\smallskip\noindent\emph{Quasisimplicity.}
Write \(Z=Z(H)\), the scalars of \(H\) by Schur's lemma. Its order is one or nineteen. For a normal subgroup the translates of a simple submodule span, so the restriction is semisimple. The isotypic components would give blocks. Hence a nonscalar normal subgroup acts irreducibly by primality of the dimension.

Let \(J\) be the preimage of a minimal nontrivial normal subgroup of \(H/Z\). If \(J/Z\) is elementary abelian, the commutator defines a nondegenerate alternating pairing into \(Z\), as the preimage of the radical centralizes \(J\). Thus \(n=19\) and \(J/Z\) is symplectic over \(\F_{19}\). Coset representatives have different weights under conjugation by \(J\) on the matrix space, so are linearly independent. Hence \(|J/Z|\le19^2\), giving dimension two. The kernel of the action on \(J/Z\) is \(J\): a scalar commutator character can be cancelled by a representative via the pairing, leaving an element centralizing \(J\). Thus \(H/J\) embeds in \(\mathrm{Sp}_2(19)\) of order 6840. This leaves no factor seven in \(|H|\), impossible since \(P\ne I\).

Otherwise \(J/Z\) is a product of isomorphic nonabelian simple groups. Distinct factors lift to commuting groups because cross commutators give homomorphisms from perfect groups to scalars. A simple submodule of the first preimage has translates under the others of the same type spanning the module, so this preimage already acts irreducibly. All others would be scalar. The same commutator argument gives trivial centralizer of \(J/Z\) in \(H/Z\). Solubility of outer automorphism groups \cite[Lemma 3.2]{Ts} and perfectness imply \(H/Z=J/Z\).

\smallskip\noindent\emph{Nondefining characteristic and the alternating and sporadic groups.}
We use the faithful absolutely irreducible lists of \cite[Theorem 1 and Table 2, pp.~22, 31]{HM} with \cite[Table 2, pp.~100--101]{HMc}. The deleted permutation heart is self-dual. For groups of type \(\mathrm{PSL}_2(s)\) solve for \(s\) using the generic degrees \(s,s\pm1,(s\pm1)/2\). A superset of candidates is
\[
\begin{array}{c|c|c|l}
 n&s&\text{prime powers}&\text{other special rows}\\\hline
19&18,19,20,37,39&19,37&A_8,A_9,\mathrm{PSL}_3(4)\\
23&22,23,24,45,47&23,47&U_4(2),M_{24},\mathrm{Co}_3,\mathrm{Co}_2
\end{array}
\]
None of the four prime powers has \(7\mid s(s^2-1)\). The last column has no entry in characteristic two in the indicated degree. The Tits group has no factor seven either. We follow the isomorphism conventions of \cite[p.~30]{HM} and now treat groups omitted there as defining-characteristic cases.

\smallskip\noindent\emph{Defining characteristic.}
Pull the module back to the universal cover, whose central two-part acts trivially. By Steinberg restriction and tensor product as in \cite[Introduction and Theorems 2.1--2.3]{Lu}, prime degree permits just one nontrivial two-restricted highest weight up to field twist. Comparing the dual with the longest Weyl element leaves only types \(A\), odd \(D\) and \(E_6\), including twists.
\begin{itemize}
\item In \(E_6\) a nonzero dominant weight has orbit of length at least \(51840/1920=27\) by the largest proper standard parabolic of the Weyl group. In odd \(D_\ell\), \(\ell\ge5\), unequal spin coefficients give half-integral nonintegral coordinates throughout the weight set. Even sign changes act freely there, forcing even dimension. Include \(D_3\) in \(A_3\).
\item In \(A_{m-1}\) one fundamental weight gives an exterior power of degree \(\binom mi\). Interior degrees exceed \(m\) with all prime factors at most \(m\). With at least two nonzero coefficients the highest weight coordinates have at least three distinct values. Its orbit has length at least \(m(m-1)\), so \(m\le5\).
\item The possibilities at \(m=2,3\) with multiple coefficients are self-dual. At \(m=4\) non-self-duality requires unequal end coefficients, so the integral coordinate sum is odd, also after subtracting roots or translating all coordinates by the same integer. A four-cycle acts freely on the weights. At \(m=5\) three or more coefficients give orbit length at least 60. For two coefficients, index sum zero modulo five gives a self-dual weight, and otherwise a five-cycle acts freely. These divisibilities exclude both degrees.
\end{itemize}
Only the natural module, its dual and their field twists remain. They are faithful on the simply connected group. A natural linear image contains all elementary matrices over \(\F_2\). After change of basis these would preserve a nonzero bilinear form, since the \(q\)-power fixes the elementary matrices. Comparing entries at \(j,k\) under \(I+E_{ij}\) forces the \(i,k\) entry to vanish for \(k\ne j\). Choosing \(j\) outside \(i,k\) clears every entry.

\smallskip\noindent\emph{The unitary parameter.}
Duality and field twists preserve the standard group \(\SU_n(2^j)\) as a set. Multiply \(\operatorname{diag}(v,v^{-1},1,\ldots,1)\), with \(v\) of order \(2^j+1\), by a cycle on coordinates \(2,3,4\). The trace \(v+n-4\) lies in \(K\). The order of two modulo \(2^j+1\) divides \(2j\) and exceeds \(j\), hence equals \(2j\), so \(j\mid f\). A required field containing \(K\) forces \(j=f\), and equality of group orders finishes this case. In degree twenty-three the two seventh roots of multiplicity four have exponents \(3,-3\). Multiplication by \(-2^j\) preserves this set, so \(2^j\equiv\pm1\bmod7\). Two has order three, forcing \(3\mid j\).
\end{proof}

\section{Prescribing a nonic in degree nineteen}\label{sec:nonic}
We seek the three rows
\[(10,9)\quad (6,5,8)\quad (3,2,3,3,3,3,2).\tag{1}\]
A cyclic shift on three copies of a nine-dimensional space starts with nine copies of each cube root. Taking a quotient must remove three, four and one, respectively. For the product to have order seven afterwards, we prescribe three chains of length two at one and respectively four and one simple blocks at the other cube roots. We implement this prescription by intersections along one rational cubic. Geometric integrality of a second curve will supply irreducibility.

Assume henceforth \(f\equiv3\pmod6\). In \(K\) fix \(\F_{64}=\F_2[\xi]\), \(\xi^6+\xi+1=0\). Conjugation is the eighth power there. In the element \([m]\), bit \(j\) of \(m\), starting at zero, is the coefficient of \(\xi^j\). Put
\[\omega=\xi^{21}=[59],\qquad \eta=\xi^9=[24].\]
Their orders are three and seven. Equip the plane with the \(k\)-structure whose point Frobenius is \(\sigma[a:b:c]=[a^q:c^q:b^q]\). The coordinates \(a,b+c,\omega b+\omega^2c\) identify it with the usual \(k\)-plane.

For homogeneous forms \(A,U\) order \(a^ib^jc^{9-i-j}\) by decreasing \(i\), then increasing \(j\). Use the following six-bit coefficients.
{\small
\begin{verbatim}
A=[1,53,52,32,14,47,9,37,61,16,61,2,25,12,37,19,14,6,31,14,4,2,32,6,25,31,47,
   12,36,25,32,11,28,47,25,60,5,40,18,40,0,62,5,62,18,59,59,58,58,0,0,59,59,58,58]
U=[0,0,0,0,14,0,14,20,26,14,20,7,25,30,26,29,55,63,41,56,10,46,40,61,1,37,62,
   33,29,36,29,36,60,10,60,10,45,18,18,18,22,5,5,5,44,1,59,0,0,59,58,0,0,58,1]
\end{verbatim}
}
Put \(F=A+sU\). Take \(s=0\) at \(q=8\), and otherwise choose \(s\in k\) generating \(k\) over \(\F_2\). Both vectors are fixed by taking eighth powers and exchanging \(b,c\). Thus \(D=(F=0)\) descends for this structure. It avoids \(O=[1:0:0]\), where \(F(O)=1\). In the original coordinates the second and fifth coefficients are \([53]\) and \([14](1+s)\). The squaring orbit of \([53]\) is
\([53],[45],[34],[52],[44],[35]\).
Consequently the coefficients generate \(\F_{64}(s)=K\) since \(\gcd(6,f)=3\). We will recover the polynomial in these very coordinates.

\subsection{Contacts}
Take \(C:abc=b^3+c^3\), parametrized by \([z^3+1:z^2:z]\). On \(c=1\) near \(z=b=t\ne0\) use \(z-t,\ u=a-z^2-z^{-1}\). Blow up the point and continue along the strict transform of \(C\). The multiplicities of the successive strict transforms of \(D\) at the centres, recorded before each blowup, are
\[
\begin{array}{c|ccccccccc}
t&1&\omega&\omega^2&\eta&\eta^2&\eta^3&\eta^4&\eta^5&\eta^6\\\hline
m&(3,3)&4&1&2&3&3&3&3&2
\end{array}\tag{2}\label{eq:contacts}
\]
Write \(W=(3,3,4,1,2,3,3,3,3,2)\). Here are the linear tests for these assertions. For a degree \(d\) form \(H\), expand
\[z^d H(z^2+z^{-1}+u,z,1)=\sum_j u^jh_j(z).\]
The contribution of \(a^ib^vc^{d-i-v}\) to \(h_j\) is
\[\binom ij\sum_{\ell=0}^{i-j}\binom{i-j}{\ell}z^{3\ell+d-i+j+v}.\]
For a string \(m_1\ge\cdots\ge m_l\) impose
\[\operatorname{ord}_t h_j\ \ge\ \sum_{\nu=1}^l\max(0,m_\nu-j). \tag{3}\]
The right side is the maximum of \(\sum_{\nu=1}^r m_\nu-rj\) for \(0\le r\le l\). Thus the substitution \(u=(z-t)^rv'\) permits division by the required exceptional factors. Expanding at \(t\) by the binomial theorem gives a \(53\)-by-\(55\) system of rank 52. Both \(A,U\) solve it. Their \(h_3(1)\) are respectively one and zero, so the first multiplicity is exactly three. The restriction \(h_0=F(z^3+1,z^2,z)\) has degree 27 with leading and constant coefficients one. The entries of \(W\) already sum to 27. Thus every total contact attains its lower bound. Together with the first multiplicity this proves \eqref{eq:contacts} and leaves no further intersection of strict transforms.

\subsection{Geometric integrality}
Normalize each geometric irreducible factor to take value one at \(O\). For a factor of degree \(d\) write \(w\) for its multiplicities. They sum over the factors, counted with repetitions, to \(W\). Since the first pair is nonincreasing with equal totals, write \(w=(j,j,i,k',v_1,\ldots,v_6)\). The restriction degree, its extreme coefficients and the arithmetic genus after the blowups give
\[\sum_\nu w_\nu=3d,\qquad \prod_\nu t_\nu^{w_\nu}=1,\qquad 1+\frac{d^2-\sum_\nu w_\nu^2}{2}\ge0. \tag{4}\]
Here \(t_\nu\) lists one twice. The restriction orders attain equality by additivity and the total degree. For the last inequality subtract \(\sum\binom{w_\nu}2\) from \((d-1)(d-2)/2\).

Enumerate integers \(0\le w_\nu\le W_\nu\) with equal first two entries. Keep \(i\equiv k'\pmod3\), \(\sum rv_r\equiv0\bmod7\) and (4) with \(d>0\) integral. There are 82 types. In lexicographic order subtract a type bounded by the current remainder, recursing only on types at least as large in the ordering, including repetitions. Exactly seven multisets exhaust \(W\), one the singleton. The other six each have two factors of unequal degree. The smaller factor is a line of type \(0000001011\) or \(0000110100\), or a conic as below. Neither line type is stable under \(t\mapsto t^{-q}\), which fixes the cube roots and inverts the seventh roots. The unique line factor would have to be stable.

For each conic type the kernel in (3) has dimension one. The table gives the monic generator \(Q\) in the same ordering and ranks of remainders after division in \(a\).
\[
\begin{array}{c|c|cc}
w&Q&\rk(r_U)&\rk(r_U,r_A)\\\hline
0011011110&1,15,15,25,25,25&1&2\\
1100011110&1,14,14,22,0,22&0&1\\
1111001100&1,25,25,0,0,0&1&2\\
1111010010&1,23,23,0,0,0&1&2
\end{array}
\]
The rank increases in every case, so \(r_A+s r_U=0\) is impossible even over the algebraic closure. This proves geometric integrality. Since \(\sum W_\nu^2=79\), the smooth projective normalization \(T\) has genus \(h\le1+(81-79)/2=2\).

\section{A line bundle and an adjoint pencil}\label{sec:bundle}
\begin{lemma}\label{lem:bundle}
For each \(F\) above there are matrices \(M,N\) of size nine over \(K\) and a nonsingular Hermitian matrix \(B\) such that
\[F(a,b,c)=\det(aI+bM+cN),\qquad M^*B=BN.\]
The Smith columns of
\[L_3(z)=(z^3+1)I+z^2M+zN\]
at the indicated roots are exactly the strings in \eqref{eq:contacts}. Column \(j\) counts elementary divisors at \(t\) with exponent at least \(j\).
\end{lemma}
\begin{proof}
First choose a line bundle on \(T_K\) with
\[\deg\mathcal L=h-1,\qquad \sigma\mathcal L\otimes\mathcal L\simeq\omega_T,\qquad H^0(\mathcal L)=H^1(\mathcal L)=0. \tag{5}\]
Here \(\sigma\) acts by Frobenius conjugation on points, divisors and classes. We do not pull back a bundle by absolute Frobenius. Start over the algebraic closure with a class of degree \(h-1\). Correct the discrepancy between its product with its conjugate and the canonical class using \(1+\sigma\) on the degree-zero Picard variety \cite[Tag 0B9R]{St}. Geometric points of the kernel are fixed by \(\sigma^2\), so the kernel is finite and the map is onto. Comparing the corrected norm identity with its conjugate gives \(\sigma^2[\cL]=[\cL]\). To see descent to \(K\), take a representative and a descent isomorphism for a generator over a finite extension of \(K\). The full cyclic composite is a scalar commuting with the semilinear action, hence in \(K^\times\). Rescale to obtain one by surjectivity of the finite-field norm.

The Hasse--Weil bound \cite[Corollary 7.2.1]{Po} gives
\[\#(T(K)\setminus T(k))\ge q^2-q-2h(q+\sqrt q)>h-1.\]
Even at \(q=8,\ h=2\) the lower bound exceeds twelve. If \(\cL\) has a nonzero section, choose \(x\) in this difference outside its zero divisor. Then \(\sigma x\) is not a base point of \(\sigma\cL\simeq\omega_T\otimes\cL^{-1}\). Riemann--Roch and duality \cite[Tag 0BS6]{St} give
\[
\begin{aligned}
h^0(\cL(\sigma x))&=h^0(\cL),\\
h^0(\cL(\sigma x-x))&=h^0(\cL)-1 .
\end{aligned}
\]
Indeed the dual space of sections loses one dimension in the first step, and the original section is still nonzero at \(x\ne\sigma x\) in the second. This replacement preserves degree and norm. Iterating removes all sections, and Euler characteristic zero gives (5).

Project from \(O\) to the line with coordinates \([b:c]\) interchanged by conjugation. On \(T\) this gives a finite flat morphism \(\pi\) of degree nine with \(\cO_T(1)=\pi^*\cO(1)\). Then \(\mathcal E=\pi_*(\cL(1))\) is trivial of rank nine. Both cohomology groups of \(\mathcal E(-1)\) vanish, so evaluation of global sections at any geometric point is an isomorphism.

Conjugating and exchanging factors is a semilinear involution on the one-dimensional \(K\)-space of maps in the norm identity (5). Take a nonzero fixed vector, avoiding any division by two. Twist by two and apply the duality trace to obtain a perfect pairing
\[\sigma\mathcal E\otimes\mathcal E\longrightarrow\omega_{\mathbb P^1}(2)\simeq\mathcal O.\]
Choose a fixed trivialization on the right as well. Perfection holds even at ramification. For a bundle \(\mathcal D\), both \(\operatorname{Hom}(\pi_*\mathcal D,\omega_{\bP^1})\) and \(\operatorname{Hom}(\mathcal D,\omega_T)\) are naturally dual to \(H^1(T,\mathcal D)\). Take the trace corresponding to the identity of \(\omega_T\). Tensoring \(\mathcal D\) by pullbacks of arbitrary bundles on the base and using the projection formula gives the perfect sheaf duality in question.

The pairing is now a constant Hermitian matrix \(B\). Write multiplication by \(a\) from \(\mathcal E\) to \(\mathcal E(1)\) as \(bM+cN\). It is self-adjoint because \(a\) is fixed by conjugation and multiplication commutes. Comparing coefficients gives \(M^*B=BN\). Generically on \(c=1\) the function field is generated by \(a\) over \(K(b)\), with monic minimal polynomial \(F\). The line bundle has generic rank one, giving the asserted determinant in characteristic two.

It remains to verify the elementary divisors. On \(c=1,\ b=z\) the cokernel of \(aI+zM+N\) is the pushforward of the bundle from the normalization to the plane. Indeed eliminating the higher powers of \(a\) gives a free module over the \(z\)-line with \(a\) acting by the indicated matrix. Restriction to \(C\) amounts to quotienting by \(u\). Multiplication of the resulting presentation by \(z\) gives \(L_3(z)\) and preserves the elementary divisors at the nonzero roots.

After geometric completion each branch contributes a free rank-one module over a discrete valuation ring. Write \(\alpha=\nu(z-t),\ \beta=\nu(u)\). Modulo \(u\), the kernel length for multiplication by \((z-t)^j\) is \(\min(j\alpha,\beta)\). The increment at step \(j\) equals
\[\min(\alpha,\max(0,\beta-(j-1)\alpha)).\]
Successive blowups along \(C\) divide \(u\) by \(z-t\) each time. While the branch passes through the centre its multiplicity is the smaller order of the two local parameters. The increment thus equals its contribution just before blowup \(j\). Adding over branches proves \eqref{eq:contacts} for the Smith columns.
\end{proof}

\section{The strict quotient and its field}\label{sec:strict}
Let \(E\) include the first summand of \(V_0=(K^9)^{\oplus3}\). Put
\[\begin{aligned}R&=(0,M,N),\qquad X_0=I+ER,\qquad Y_0(v_1,v_2,v_3)=(v_3,v_1,v_2),\\ P_0&=X_0Y_0=\begin{pmatrix}M&N&I\\ I&0&0\\0&I&0\end{pmatrix},\\ G_0&=\operatorname{diag}(B,B,B)\begin{pmatrix}0&M&N\\ N&0&M\\ M&N&0\end{pmatrix}.\end{aligned}\]
The identity \(M^*B=BN\) makes \(G_0\) Hermitian, possibly degenerate. It is \(Y_0\)-invariant. As \(RE=0,\ E^*G_0=BR\), the operator \(ER\) is self-adjoint and square-zero, so \(X_0\) preserves the form and squares to one. Eliminating two unit blocks in the last two rows of \(zI-P_0\) gives \(L_3(z)\). Lemma~\ref{lem:bundle} therefore gives the Jordan columns of \(P_0\).

\subsection{The radical}
The rows of \(G_0\) and the telescoping identity give
\[
\operatorname{rad}G_0=\bigcap_{j=0}^2\ker(RY_0^j)=\ker(P_0^3-I),
\qquad P_0^3-Y_0^3=\sum_{j=0}^2P_0^{2-j}ER Y_0^{j+1}.
\]
Indeed \([E,\ P_0E,\ P_0^2E]\) is block triangular with identity diagonal, so the summands applied to a vector vanish separately if their sum does. On the radical \(X_0=I,\ P_0=Y_0\). Since \(z^3-1\) is separable, quotienting removes just the first column at each cube root. Each chain there loses one cell, a loss of \(3+4+1=8\) dimensions. Three cells remain at one, and the six other seventh roots are unaffected.

The quotient \(V\) has dimension nineteen with a nondegenerate Hermitian form. Denote the induced operators by \(X,Y,P\). The three original multiplicities nine for \(Y_0\) become \(6,5,8\). The product \(P\) is semisimple with the multiplicities in (1). Now \(X\) is unipotent and \(\det Y=\omega^{5+16}=1\). Identifying the form with the standard one gives \(X,Y\in S_{19}\) with \(X^2=Y^3=P^7=I\).

\subsection{Recovery from the ordered pair}
Geometric integrality implies that \(M,N\) have no proper nonzero common geometric invariant space, since block triangularization would factor \(F\). In particular their common kernel vanishes and their images span. Thus the first summand meets the radical trivially, and \(R\) is onto. The image of this summand is \(D_0=\im(X-I)\) of dimension nine. On it we recover
\[M=\big((X-I)Y\big)|_{D_0},\qquad N=\big((X-I)Y^2\big)|_{D_0}. \tag{6}\]
If \(W\) is a common geometric invariant space in \(V\), then \((X-I)W\subseteq D_0\) is stable under both matrices. If it equals \(D_0\), the three cyclic translates span the quotient, so \(W=V\). If it vanishes, any lift of any vector in \(W\) and its cyclic translates are killed by \(R\), since the first summand misses the radical. Thus each lift lies in the radical and \(W=0\). This proves absolute irreducibility. The unequal nontrivial multiplicities of \(Y\) exclude self-duality.

The restrictions in (6) concern the two composites. We do not need \(Y\) to preserve \(D_0\). Any simultaneous field of definition gives a basis of this image space and contains all the coefficients of \(\det(aI+bM+cN)\). Simultaneous conjugacy uses a common change of basis on \(D_0\) and leaves the variables unchanged. Thus even though the curve has a twisted \(k\)-structure, the field contains \(K\) by Section~\ref{sec:nonic}. Lemma~\ref{lem:rec} proves generation of \(S_{19}\).

\section{All central values and three pairs for \texorpdfstring{\(q=512\)}{q=512}}\label{sec:lifts}
\subsection{Normalization}
Let \(f=18j+9\) and write \(G=S_{19}, Z=Z_{19}\). Squaring and taking seventh powers are bijections of \(Z\). Adjusting first \(X\), then \(Y\), gives a unique lift of each projective pair with
\[X^2=P^7=I,\qquad Y^3=uI\in Z.\tag{7}\]
If \(H\) is generated by the lifts then \(HZ=G\), so \(G=G'=(HZ)'=H'\) by perfectness \cite[Theorem 5.5 and its proof]{Ca}. A nonidentity \(u\) forces \(|Y|=57\). With \(v=u^{13}\) one has \(v^3=u\), but replacing \(Y\) by \(v^{-1}Y\) makes the seventh power of the product equal to \(v^{-7}I\ne I\). Simultaneous inner conjugation preserves the unique normalized value. In conventions using the invariant \((X^2)^{21}(Y^3)^{14}(P^7)^{-6}\), the same pair gives \(u^{14}I\). These powers cancel independent scalar changes of the lifts, and the fourteenth power permutes the centre.

Conversely, suppose (7) holds with \(u\ne1\). On any common geometric invariant subspace of dimension \(d\) we have \(\det Y=\det P\), since \(X\) is unipotent. This determinant has order dividing seven and cube \(u^d\), whence \(19\mid d\). The pair is absolutely irreducible and the scalar \(uI\) excludes self-duality. Every simultaneous field of definition contains \(\F_2(u)=\F_{2^{18}}\). If a word trace generates \(k\), their compositum is \(K\), since \(\gcd(f,18)=9\). Lemma~\ref{lem:rec} gives generation. At \(q=512\) the scalar alone suffices.

\subsection{An eight-dimensional pencil}
Write \(Q=2^{18}\) and choose in \(K\) the field
\[F=\mathbb F_2[T]/(T^{18}+T^5+T^2+T+1).\]
In the rest of this section and Appendix~\ref{app:pencil} the encoding \([a]\) uses the low-to-high bits of \(a\) in \(1,T,\ldots,T^{17}\). Modular powering gives \(T^{Q-1}=1\) and \(T^{(Q-1)/r}\ne1\) for \(r=3,7,19,73\), the distinct prime divisors of \(Q-1=3^3\cdot7\cdot19\cdot73\). Thus the powers of \(T\) exhaust the nonzero elements of the quotient ring. Conjugation restricts to the 512th power. Put
\[
\begin{aligned}
v&=T^{(Q-1)/19}=[231490],&u&=v^3=[109658],\\
\theta&=T^{(Q-1)/3}=[95781],&z&=T^{(Q-1)/7}=[85488].
\end{aligned}
\]
\[
 S=\operatorname{diag}(z,z,z^2,z^2,z^2,z^4,z^4,z^4),\quad
 \phi(t)=t^2+[117014]t+[54966].
\]
Let \(B=\sum_{i=0}^6 B_it^i\), with the Hermitian matrices of Appendix~\ref{app:pencil}, and take \(t\in k\). Write \(b=\det B,\ C(x)=xBS+uSB\). For \(b\ne0\) put
\[D=B^{-1}S^{-1}B,\qquad M=D+uD^{-1}S^{-1}+S,\qquad N=uS^{-1}+DS+uD^{-1}.\]
The finite polynomial checks are
\[
\begin{aligned}
 &\deg b=32,\qquad b(0)=[19177],\\
 &\rk C(1),\ \rk C(v)\le5,\qquad \rk C(v\theta),\ \rk C(v\theta^2)\le7,\\
 &\tr((bM)(bN))=ub^2(\phi(t)+1).
\end{aligned}\tag{8}
\]
Work with ascending coefficient vectors and ordinary convolution. For row and column sets \(I,J\), take \(i=\min I\) and form
\[
d(I,J)=\sum_{j\in J} C_{ij}d(I\setminus\{i\},J\setminus\{j\}),\qquad d(\varnothing,\varnothing)=1.
\]
For the first two roots each of the \(\binom86^2=784\) minors of order six vanishes identically. For the other two the determinants vanish identically. Using the same recurrence for the adjugate in \(bB^{-1}\), both sides of the trace identity are of degree 66 with equal coefficients. No reduction as functions on a finite field is made.

\smallskip\noindent\emph{The quotient.}
Since \(S^*=S\) and \(u\bar u=1\), we have \(BN=uM^*B\). Multiplying in the stated order gives
\[
\begin{aligned}
 L(x)&=x^3I+x^2M+xN+uI\\
 &=(xI+D)(xI+uD^{-1}S^{-1})(xI+S),\\
 BL(x)&=(xI+S^{-1})C(x)S^{-1}(xI+S).
\end{aligned}
\]
With \(E=BM,\ F_1=BN=uE^*\), take three blocks of size eight and set
\[X_0=\begin{pmatrix}I&M&N\\0&I&0\\0&0&I\end{pmatrix},\quad Y_0=\begin{pmatrix}0&0&uI\\I&0&0\\0&I&0\end{pmatrix},\quad J_0=\begin{pmatrix}0&E&F_1\\E^*&0&E\\F_1^*&E^*&0\end{pmatrix}.\]
The block shift preserves \(J_0\) and \(Y_0^3=uI\). The only possibly nonzero part of \(J_0(X_0-I)\) is its lower two-by-two block array \(\binom{M^*}{N^*}B(M\ N)\). Hence \(X_0-I\) is self-adjoint and square-zero, and \(X_0\) preserves the form.

The \(x\)-eigenvectors of \(P_0=X_0Y_0\) are precisely \((x^2w,xw,w)^{\mathsf t}\) with \(L(x)w=0\). The rightmost factor of \(BL(x)\) gives nullity at least \(2,3,3\) at \(z,z^2,z^4\), and the leftmost factor gives the same bounds at the inverses. By (8) we also obtain \(3,3,1,1\) at \(1,v,v\theta,v\theta^2\). The ten roots are distinct and the bounds sum to 24, so they are exact and \(P_0\) is semisimple.

The radical is stable under the semisimple \(Y_0\). For \(x^3=u\) the same vector shape describes its whole \(x\)-eigenspace before imposing \(L(x)w=0\). Orthogonality to the first block says \((xM+N)w=0\), equivalent here to \(L(x)w=0\). Cyclic translation gives orthogonality to all three blocks. Thus the radical consists of the three indicated \(P_0\)-eigenspaces, has dimension \(3+1+1=5\), and is fixed pointwise by \(X_0\).

On the nondegenerate quotient of dimension nineteen, the multiplicities of \(Y,XY\) at \(v\theta^i,z^i\) respectively, starting at zero, are
\[(5,7,7),\qquad (3,2,3,3,3,3,2).\]
Hence \(\det Y=v^{19}\theta^{21}=1\). The involution is unipotent and (7) holds. In \(X_0Y_0X_0Y_0^{-1}\) the terms linear in \(X_0-I\) have trace zero. The quadratic term contributes \(u^{-1}MN\) on the first diagonal block only. Removing the five-dimensional identity action and applying (8) gives
\[\operatorname{tr}(XYXY^{-1})=1+u^{-1}\operatorname{tr}(MN)=\phi(t).\]
The coefficients of \(\phi\) are fixed by the 512th power. Fewer than \(2\sqrt q\) elements of \(k\) belong to proper subfields, by summing \(2^i\) up to \(\lfloor f/2\rfloor\). Each has at most two preimages. Including the zeros of \(b\) discards fewer than \(32+4\sqrt q<q\) parameters. The remaining choices give generation by the first subsection. Successive entrywise squaring of the matrices and form realizes all eighteen nonidentity values \(u^{2^i}\). Section~\ref{sec:strict} supplies the identity. This proves Theorem~\ref{thm:lift}.

\subsection{Three pairs in the same matrix field}\label{sec:three}
Set \(q=512\). All three pairs are defined over \(F\). The last column gives the group before projection.
\[
\begin{array}{l|ccc|l}
\text{choice}&Y^3\text{ (scalar)}&\rk(X-I)&|Y|&\langle X,Y\rangle\\\hline
s=[55147]&1&9&3&\SU_{19}(512)\\
t=0 &[109658]&8&57&\SU_{19}(512)\\
s=0\text{ from }q=8&1&9&3&\SU_{19}(8)
\end{array}
\]

\emph{First pair.} Embed the coefficient field of the nonic by \(\xi=[85627]\), which satisfies \(\xi^6+\xi+1=0\). Take \(s=T^{513}=[55147]\) of order 511. In the monomial order of Section~\ref{sec:nonic}, the second and fifth coefficients become
\[
c_2=1+\xi^2+\xi^4+\xi^5=[15317],\qquad
c_5=(\xi+\xi^2+\xi^3)(1+s)=[238259].
\]
Their degrees over the prime field are six and nine. By (6) these two values are recovered from the quotient by the eight-dimensional radical. They generate \(F\), without assuming the generated group already contains the centre. This specifies a curve parameter. Existence of the matrices still uses Lemma~\ref{lem:bundle}.

\emph{Second pair.} Here \(b(0)=[19177]\). The pivot columns of \(J_0\) in order are the first nineteen, indexed by \(I_0\). Put
\[
 H_0=J_0[I_0,I_0],\quad\det H_0=[176809],\quad
 A=H_0^{-1}(J_0 A_0)[I_0,I_0]\quad(A_0=X_0,Y_0).
\]
The corresponding coordinate vectors form a basis modulo the radical, and pairing with them determines the quotient coordinates. Elimination gives \(\dim\ker(X-I)=11\) and the eigenspace dimensions just obtained. Direct multiplication yields \(A^*H_0 A=H_0,\ \det A=1\) and
\[
 X^2=(XY)^7=I,\qquad Y^3=[109658]I,\qquad \tr(XYXY^{-1})=[54966].
\]
The word trace has squaring orbit of size nine. The normalized cube already determines the field in this case. Changing \(Y\) to its order-three lift gives seventh power \([58841]I\) for the new product. These projective generators cannot be simultaneously inner conjugate to the first pair.

Although the two seventh-root rows both read \((3,2,3,3,3,3,2)\) in their respective conventions, the first uses powers of \(\xi^9=z^4\) and the second uses \(z\). In \(z\)-order the first reads \((3,3,3,2,2,3,3)\), by taking entry \(2i\bmod7\) with indices starting at zero. Likewise \(\xi^{21}=\theta^2\).

\emph{Third pair.} Extend scalars on the strict pair for \(q=8,\ s=0\). The 512th power on \(\F_{64}\) equals the eighth power. The pair remains unitary and absolutely irreducible and has the same three local rows as the first pair in its root ordering. Every word still takes values in the original group. The two group orders have 2-parts \(2^{513}\) and \(2^{1539}\), unaffected by central projection. Thus even after projection this image is proper.

\section{Unitary masses in degree twenty-three}\label{sec:mass}
We continue with \(f\equiv3\pmod6\). Our argument counts solutions with prescribed local data, subtracts reducible solutions in two stages, and finally bounds the absolutely irreducible classes defined over proper subfields. For the first two operations we count ordered triples divided by the group order. For the last we count orbits.

Choose primitive cube and seventh roots in \(K\), indexing by powers from zero. The map \(\sigma:\lambda\mapsto\lambda^{-q}\) fixes each cube root and pairs seventh roots by inversion. Use the table
\[T=((12,11),(8,6,9),(3,3,3,4,4,3,3)).\]
The first row gives actual Jordan columns of \(X\), so \(N=X-I\) satisfies \(N^2=0,\ \rk N=11\). The exponent sums in the other rows are 24 and 70, so all three determinants are one. The \(Y\)-row excludes self-duality. Phases and determinant tests for product one use \(P^{-1}\) in the third position.

A label \(a\) is a triple of rows of common sum \(n_a\). Take dot products over all geometric root positions, using columns in the first row. Put
\[D(a,b)=a\cdot b-n_an_b,\qquad H(a)=D(a,a)/2,\qquad g(a)=2-2H(a).\]
The squared row sums of \(T\) are \(265,181,77\), giving \(g(T)=8\). Write \(R_a\) for the actual number of solutions with label \(a\) divided by \(|U_{n_a}(q)|\). An absolutely irreducible solution has stabilizer the \(q+1\) scalars. Two geometrically equivalent absolutely irreducible unitary realizations have a nonzero intertwiner over \(K\) by linear algebra. Its adjoint times itself is a nonzero fixed-field scalar, removable by the quadratic norm. Hence there is at most one unitary orbit per such geometric class. We count over the given field from the start.

Equivalently sum the product of three class indicators over all product-one triples and divide by the group order. We allow an arbitrary class function in place of the first indicator. Introduce two ordered slots \(v=(v_0,v_1)\), both at root one, and use the star product of the two identity indicators in ranks \(v_0,v_1\). With unchanged other rows suppressed, call the resulting virtual mass \(J_v\). Write \(Q=-q\), and denote a Gaussian polynomial by \(\genfrac{[}{]}{0pt}{}{a}{b}_Q\). The class parametrization, centralizers and characteristic map in \cite[Propositions 3.1, 3.2, 4.1 and (4.3)--(4.4)]{TV} give
\[J_v=\sum_{0\le b\le\min(v_0,v_1)}\genfrac{[}{]}{0pt}{}{n-2b}{v_0-b}_{Q}\ R_{(n-b,b)}.\tag{9}\]
Indeed, in the ordinary linear group the intermediate space of a two-step flag lowered by a square-zero operator of rank \(b\) lies between its image and its kernel. The intervening quotient has dimension \(n-2b\). The Hall polynomial is the displayed Gaussian polynomial, evaluated at \(-q\) for the unitary star product. For \(v=(n-i,i)\), subtract terms with \(b<i\) in increasing order of \(i\). The coefficient at \(b=i\) is one.

For example, \(J_{(1,1)}=(1-q)R_{(2,0)}+R_{(1,1)}\). The first coefficient can be negative. In degree twenty-three a twelve-dimensional totally isotropic first step would even exceed the Witt index eleven. Actual isotropic submodules enter in Section~\ref{sec:reducible}, with positive multiplicities and actual ranks.

\section{Two inversions with labelled slots}\label{sec:inversion}
For class functions \(A,B,C\) on a finite group \(L\), put
\(\langle A,\chi\rangle=|L|^{-1}\sum_x A(x)\overline{\chi(x)}\).
Diagonalizing central convolution gives
\[\frac{1}{|L|}\sum_{xyz=1} A(x)B(y)C(z)= |L|\sum_{\chi\in\operatorname{Irr}L}\frac{\langle A,\chi\rangle\langle B,\chi\rangle\langle C,\chi\rangle}{\chi(1)}.\]
The denominator \(\chi(1)/|L|\) pairs the character with the identity indicator. We first invert periods of multiplicative characters to obtain the virtual mass and then use (9) to recover the actual ranks.

A slot \(O\) is a root orbit of length \(l_O\), with capacity \(m_O\) per root. Each first-row slot has length one. It records an ordered step on the left of (9) and an actual column on the right. Put \(\epsilon_a=(-1)^{\sum_O(l_O-1)m_O}\). Keep the ordering of the forward spectrum of \(P\), inverting its roots only in phases.

\subsection{The sign and the logarithm}
Put \(E_0=1,\ E_a=Q^{H(a)}J_a\) for nonempty labels. Take the ordinary logarithm \(W=\log E\) in the series ring with one variable per labelled slot. Define
\[\mathcal R_e(a)=\{v\ge0:\ \sigma^e v=v,\ \sum_{j=0}^{e-1}\sigma^jv=a\},\qquad D_a=\gcd_O(l_Om_O).\]
The equality in \(\mathcal R_e\) is on geometric coordinates, repeating each capacity at every root. All three rows of \(v\) have the same total. When extracting coefficients, use one exponent per orbit, the multiplicity at a single root. For \(v\) use the orbits under \(\sigma^e\). Write \(\Delta(v)\) for the product of the three rows of roots with these multiplicities, with the third row inverted. The formula is
\[
\begin{aligned}
W_a&=\sum_{e\mid D_a}\ \sum_{\substack{v\in\mathcal R_e(a)\\\Delta(v)=1}}
 \frac{\epsilon_a\epsilon_v Q^{eH(v)}}{e|Q^e-1|}G_v(Q^e),\\
E_a&=W_a+\sum_{\substack{b+c=a\\n_b,n_c>0}}\frac{n_b}{n_a}W_bE_c.
\end{aligned}\tag{10}
\]

Here is the precise normalization of \(G\). In row \(i\) let \(z_O\) be the slot variables with \(z^a=\prod_Oz_O^{m_O}\). Write \(n(\lambda)=\sum_j(j-1)\lambda_j\), \(h(b)\) for a hook length and \(s_\lambda(i)\) for the Schur function with the power sums below. Set
\[
\begin{aligned}
p_j(i)&=\sum_{\substack{O\ \text{in row }i\\l_O\mid j}}\frac{l_Oz_O^{j/l_O}}{1-t^j},\\
L_a(t)&=[z^a]\log\left(\sum_\lambda t^{-n(\lambda)}\prod_{b\in\lambda}(1-t^{h(b)})\prod_{i=1}^3s_\lambda(i)\right).
\end{aligned}
\]
The empty partition contributes one. With the current orbit convention put
\[G_a(t)=\epsilon_a t^{n_a-H(a)}(t-1)^2\sum_{d\mid D_a}\frac{\mu(d)}d\sum_{b\in\mathcal R_d(a)}L_b(t^d).\tag{11}\]

\begin{proof}[Proof of (10)]
We may conjugate all the characters simultaneously in the convolution sum. The Schur basis gives irreducible characters up to sign by \cite[Theorems 4.1--4.2 and Corollary 4.3]{TV}. That sign cancels in three factors divided by one. For a character orbit of length \(d\) and a part \(j\), the sign in \cite[(4.4)]{TV} is
\((-1)^{dj-1}=(-1)^{(d-1)j}(-1)^{j-1}\).
The last sign transposes the partition simultaneously at all four occurrences. The first cancels by homogeneity.

In a slot of length \(l\) put \(t=Q^l\). The semisimple Green value for the power sum of type \(\rho\) is
\(\prod_{i=1}^m(1-t^i)/\prod_{j\in\rho}(1-t^j)\).
Divide by the actual centralizer order
\((-1)^{(l+1)m}t^{\binom m2}\prod_{i=1}^m(1-t^i)\).
The denominators for the parts and the external sign remain. At root one the two-slot star product gives
\(Q^{-\binom{v_0}2-\binom{v_1}2}e_{v_0}e_{v_1}\).
Distributing the power sums to these two positions counts assignments of repeated parts with labels. The principal specialization at the identity produces the hook product. The total exponent difference is
\(\binom n2-\sum_O l_O\binom{m_O}2=n-H(a)\),
where the sum runs over all three rows. Multiplication by \(Q^{H(a)}\) therefore leaves the multiplicative factor \(\epsilon_a Q^n\).

Taking the logarithm of the product over independent character orbits leaves a single orbit. For length \(d\), a part of size \(dj\) is distributed over the slots refined by the \(d\)th power of the action, giving \(b\in\mathcal R_d(a)\). To count characters of exact period \(d\), use M\"obius inversion and divide by the \(d\) starting points. Characters of period dividing \(e\mid d\) are lifted by the cyclic norm, whose character sum is
\[
 |Q^e-1|\ \mathbf1_{\Delta(b)^{(Q^d-1)/(Q^e-1)}=1}.
\]
Summing the \(d/e\) translates of \(b\) by \(\sigma^e\) gives \(v\) and turns the indicator into \(\Delta(v)=1\). Conversely a refinement of \(v\) for this action followed by its \(e\) translates gives the required refinement of \(a\). Writing \(d=e(d/e)\), the remaining sum is exactly the one in (11) for \(v\) at \(t=Q^e\). The factor \(|Q^e-1|/(Q^e-1)^2\) is \(1/|Q^e-1|\). This gives the first part of (10). Applying the dimension Euler derivative to \(E=\exp W\) gives the second. In particular the inner sum in (11) has no further determinant condition.
\end{proof}

\subsection{Splitting a two-cycle}
Substitute \(x,-x\) for the two variables of a split pair. Only even power sums remain. At total degree \(2m\) write the two capacities as \(m+i,m-i\). The balanced sign \((-1)^m\) cancels the external sign, and \(H\) increases by \(i^2\). Thus the split contributions have weights \((-1)^it^{i^2}\), \(-m\le i\le m\). In the term indexed by \(d\) in (11), odd \(d\) keeps the opposite signs and restores a single two-cycle. Even \(d\) makes the signs agree and gives two labelled fixed slots, allowing every distribution of \(2m/d\). This proves the substitution for all terms.

In our nonempty states \(D_a\) is one or two. At length one make the substitution independently for the three pairs of seventh roots. At length two halve the first two rows and the third row's identity slot, then distribute \(m_i\) as \(j_i,m_i-j_i\) over inverse roots. Require \(\sum_{i=1}^3i(2j_i-m_i)\equiv0\bmod7\). The sign is \((-1)^{\sum m_i}\). Assignments remain labelled throughout. Appendix~\ref{app:count} gives the combined formula.

\subsection{Split polynomials and a degree cutoff}\label{sec:cut}
For split slot data \(A\), the function \(G_A(t)\) is a polynomial of degree at most \(g(A)\), zero for negative \(g(A)\), and
\[G_A(t^{-1})=t^{-g(A)}G_A(t).\]
To prove polynomiality use an auxiliary general linear group. Let \(r\) be the gcd of the capacities. Work in characteristic prime to \(r\), prescribing the total root product with exponents divided by \(r\) to be a primitive \(r\)th root. The reduced character is primitive, so the fibre in the split torus is geometrically irreducible. Root collisions within a row and unit products for nonproportional proper sublabels cut out proper closed subsets. Proportional proper sublabels are excluded by primitivity of the chosen value. Choose a point outside these loci over a finite field and keep it over all extensions. Every solution is absolutely irreducible, since the determinant on a proper invariant space would give an excluded sublabel. In this auxiliary problem the slots have distinct roots, including the first row. The orders of the auxiliary eigenvalues are unrestricted.

The ordinary linear characteristic map \cite[Ch.~IV, \S\S4 and 6]{Ma} gives the same calculation with positive parameter \(t\). All lower products vanish and the outer phase permits only the period-one term: every proper division of the capacities gives a nonunit product. Hence \(G_A(t)\) counts simultaneous classes. At an absolutely irreducible solution the annihilator of the differential of multiplication on the three conjugacy classes, translating by successive prefixes and using the trace pairing, is the common centralizer of dimension one. The fibre has dimension \(n^2-1+g(A)\). Noether normalization on a finite affine cover bounds its point count by a constant times that power of \(t\). Division by the orbit length \(|\GL_n(t)|/(t-1)\) gives \(O(t^{g(A)})\). Divide the rational function into polynomial and proper parts, clearing the fixed denominators of the polynomial part. The remaining proper fraction tends to zero through integers on this sequence and must vanish identically.

Under \(t\mapsto t^{-1}\) the split power sums acquire factors \(-t^j\), transposing all three partitions up to homogeneous factors. Using \(\sum_{b\in\lambda}h(b)=|\lambda|+n(\lambda)+n(\lambda')\), the logarithmic sum in (11) acquires \(t^{2n}\). Its prefactor then gives the claimed reciprocity. This permission to discard negative defects applies only to the split polynomials.

Here are details for a finite computation. Put \(y=1/t\). For each divisor \(d\) of all capacities set \(R=A/d,\ m=n/d,\ u=y^d\). For a row \(b\) put
\[
 P_b(j)=\min_{\sum c_i=j,\ 0\le c_i\le b_i}\sum_i\binom{c_i}{2},\qquad
 h_R(j)=j-\binom j2+\sum_{b\text{ row of }R}P_b(j).
\]
Compute Schur functions by \(h_0=1,\ rh_r=\sum_{i=1}^rp_i h_{r-i}\) and \(s_\lambda=\det(h_{\lambda_i-i+j})\) with negative indices zero. The complete symmetric functions \(h_r\) are distinct from the cost \(h_R(j)\).

In the logarithm collect the parts of the nonempty partitions in each multiset into \(\alpha\vdash m\). For \(k\) partitions with multiplicities \(m_\lambda\) the coefficient is \((-1)^{k-1}(k-1)!/\prod m_\lambda!\). Retain only multisets with
\(d\sum_{j\in\alpha}h_R(j)\le1\).
Compute through degree \(g(A)/2\) and reflect.

Indeed after inversion each Schur function uses the transposed partition on letters \(z_i u^r\), \(r\ge0\). Including the hooks gives the outside factor
\[
 u^{2m-\sum_{j\in\alpha}\binom j2}\prod_{\lambda,b\in\lambda}(1-u^{h(b)}).
\]
In the dual Jacobi--Trudi expansion the resulting nonnegative parts, sorted, dominate the original partition. Each elementary function has coefficients
\[[z^c]e_{\sum c_i}=\frac{u^{\sum_i\binom{c_i}2}}{\prod_i\prod_{j=1}^{c_i}(1-u^j)}.\]
The marginal costs of \(P_b\) are the merged sorted lists \(0,\ldots,b_i-1\). By discrete convexity the row costs at least \(\sum_{j\in\alpha}P_b(j)\) degrees. Restoring (11) in \(y^{g(A)}G_A(1/y)\) gives minimum degree at least \(d\sum h_R(j)-H(A)\), with midpoint \(1-H(A)\). This proves the cutoff. The 89 split shapes used for the calculation and checks can all be computed at their original capacities. For example the sorted rows \((12,11),(9,8,6),(4,4,3,3,3,3,3)\) give ascending coefficients
\[
 (1,9,56,262,792,262,56,9,1).
\]

\section{The constituents and the finite range of summation}\label{sec:plans}
\begin{lemma}\label{lem:plans}
The seventeen multisets in the second array below include all possible geometric composition factors, with multiplicities, for \(T\). All simple factors over \(K\) are absolutely irreducible.
\end{lemma}
\begin{proof}
Each geometric simple factor has determinant one at every position since the triangle group is perfect. Scott's inequality on endomorphisms gives \(H(x)\le1\) and on homomorphisms between nonisomorphic simple modules gives \(D(x,y)\le0\). The first row contributes the dot product of columns because a pair of blocks contributes the shorter length. In a subquotient with an induced two-step lowering flag, the true columns dominate the sorted steps. Replacing them by the sorted steps cannot increase the sum of squares or the dot product with a decreasing reference row.

First construct reference modules. Enumerate the three nonnegative rows of equal total at most twelve, imposing the determinant congruences on the last two rows and \(H\le1\). Keep both orders in the first row for addition. Use the fifteen labels with decreasing first row, \(H=1\), admitting no sum of two nonempty admissible labels. A binary check suffices. Indeed if \(a=\sum x_i\) has \(s\ge2\) terms and \(H\le1\) for \(a\) and each term, some \(D(a,x_i)\ge H(a)\). Otherwise integrality would give \(2H(a)\le s(H(a)-1)\), impossible. Deleting this term leaves \(H(a-x_i)\le1\), so the test recurses. The references are \(A\) through \(I\) in the first array and six labels with first two rows \((3,3),(2,2,2)\) and last rows
\[1010211,\quad1011102,\quad1100121,\quad1112010,\quad1121001,\quad1201110.\]
The second and sixth strings are exchanged by inversion. Their weighted sums are \(21\) and \(14\). The initial enumeration has 335 ordered labels, with no coordinate bounds from \(T\).

Verify the references before using them. In \(\GL_{n_a}(K)\) use ordinary Gaussian flag counts. Formula (10) with positive split parameter \(q^2\) gives \(W=q^2/(q^2-1)\) for each of these fifteen inputs. No lower product contributes. The mass with flag is \(1/(q^2-1)\). A proper geometric submodule would induce a forbidden binary split. A more unequal actual column pair violates the endomorphism bound. Thus all fifteen reference modules exist with the stated columns.

Now enumerate possible simple labels in dimensions one through twenty-three, bounding the semisimple entries by those of \(T\) and taking decreasing first row. Apply the intertwiner test against each reference of strictly smaller degree. Group labels into singletons or pairs under conjugate duality. Take multisets with repetition in a fixed order, filling the last two rows exactly. The total number of two-blocks must not exceed eleven. This is enough to allocate the steps \(12,11\): each two-block uses both steps once and the singletons fill the rest. In particular the first column sums need not equal twelve. Extensions may decrease the kernel, as the entry 14 in row 3 illustrates. The counts are
\[
\begin{array}{l|r}
\text{determinant and endomorphism tests}&1273\\
\text{intertwiner tests}&130\\
\text{conjugate-dual packets}&86\\
\text{completed multisets}&17
\end{array}
\]
The 130 labels form 42 singletons and 44 pairs. Only 46 of these 86 packets fit the capacities individually. Testing against every reference other than the label itself gives the identical set of 130 labels.
In the first array the digits follow the exponent order for \(P\). Among the labels that occur in complete multisets only \(E,F\) are exchanged. The final column singles out proper decompositions possible without an isotropic simple submodule.
\[
\begin{array}{c|r|c|c|c|r}
 &n&X&Y&P&g\\\hline
A&1&1,0&1,0,0&1000000&0\\
B&2&1,1&0,1,1&0001100&0\\
C&2&1,1&0,1,1&0010010&0\\
D&2&1,1&0,1,1&0100001&0\\
E&3&2,1&1,1,1&0001011&0\\
F&3&2,1&1,1,1&0110100&0\\
G&4&2,2&2,1,1&0011110&0\\
H&4&2,2&2,1,1&0101101&0\\
I&4&2,2&2,1,1&0110011&0\\
J&6&3,3&2,2,2&0111111&2\\
K&13&7,6&4,3,6&1222222&0\\
L&14&7,7&5,3,6&2222222&2\\
M&15&8,7&4,4,7&3222222&0\\
N&19&10,9&6,5,8&1333333&2\\
O&19&10,9&6,5,8&3233332&4\\
P&19&10,9&6,5,8&3323323&4\\
Q&20&10,10&7,5,8&2333333&6\\
R&20&11,9&7,5,8&2333333&4\\
S&23&12,11&8,6,9&3334433&8\\
\end{array}
\qquad
\begin{array}{r|l|c|c}
 &\text{factors}&\sum X&\text{use}\\\hline
0&AABBIK&13,10&\text{no}\\
1&AABCHK&13,10&\text{no}\\
2&AABDGK&13,10&\text{no}\\
3&AABEFK&14,9&\text{no}\\
4&AABJK&13,10&\text{no}\\
5&AABN&13,10&\text{no}\\
6&ABBIL&12,11&\text{no}\\
7&ABCHL&12,11&\text{yes}\\
8&ABDGL&12,11&\text{yes}\\
9&ABEFL&13,10&\text{no}\\
10&ABJL&12,11&\text{yes}\\
11&ABQ&12,11&\text{yes}\\
12&ABR&13,10&\text{no}\\
13&GHM&12,11&\text{yes}\\
14&GP&12,11&\text{yes}\\
15&HO&12,11&\text{yes}\\
16&S&12,11&\text{whole}\\
\end{array}
\]
The Frobenius of \(K\) fixes every label. Repeated labels have \(g=0\) and multiplicity at most two. Two nonisomorphic geometric simple modules with the same rigid label would give \(2=D(x,x)\le0\). A simple module over \(K\) splits geometrically into a single orbit of distinct conjugates, since its endomorphism division ring is a finite field. There is therefore no closed point of degree greater than one.
\end{proof}

\subsection{The support of the recursion}
Take all unitary-stable submultisets of each row. For summed first columns \((a,b)\) include \((j,a+b-j)\) for \(b\le j\le a\), adding the last two rows as given. This gives 237 ordered states or 140 representatives after sorting the first row, including the empty state. Of the 139 nonempty representatives, 126 have \(D_a=1\) and thirteen have \(D_a=2\).

Kernel dimensions are subadditive in extensions. Each actual term in the triangular inversion thus refines to such a composition. For each nonzero factor in a product of virtual masses in the logarithm, choose a nonzero summand in the expansion at actual Jordan types. The sum of the ranks of \(X-I\) on the composition factors is at most its rank on the module. Reinsert the unused factors of the original multiset. The semisimple rows still fit and the total number of two-blocks is at most eleven. Each one-block can be assigned to either labelled slot. Consequently all the partial sums needed in the product lie in the indicated support. This also applies to the triangular inversion. Equal slots retain distinct positions. Sorting is used only for table lookup.

Of the 66 representatives of negative defect, \emph{three have nonzero logarithmic coefficients}. They are \(2A,2B,2(A+B)\), with columnwise sums. All three have \(g=-6\) and value \(q^2/(2q^2-2)\). For \(2A\), for instance, the coefficient is
\[\frac{Q^4}{q(q-1)(q+1)^2}-\frac{Q^2}{2(q+1)^2}=\frac{q^2}{2(q^2-1)}.\]
This equals \(32/63\) at eight and \(131072/262143\) at 512. Discarding these terms before splitting would corrupt exponentiation. After (10) and (9) there are 136 nonzero actual masses including the empty state. Two checks are
\[J_T(8)=14986270128491/8680203,\qquad R_T(8)=712960360312/413343.\]

\section{Two bounds for reducible solutions}\label{sec:reducible}
\subsection{No totally isotropic simple submodule}
Every simple submodule here is nondegenerate and splits off orthogonally. Two isometric copies would give a totally isotropic graph in characteristic two. Copies with the same rigid label are geometrically isomorphic by Lemma~\ref{lem:plans} and isometric by the norm argument of Section~\ref{sec:mass}. The two exchanged labels cannot individually be nondegenerate. Only rows \(7,8,10,11,13,14,15\) remain, since direct sums must add the actual columns.

Use the scale \(A_*=(q+1)R_T\) and denote the direct sum bound on that scale by \(B\). For each row multiply \(1/(q+1)\) for every rigid label and the full actual mass for each other label, then multiply by \(q+1\). Distinct simple summands have no off-diagonal intertwiners and require no permutation factor. Replacing simple masses by total masses can only increase the bound. Rows 7 and 8 each give \(q^2/(q+1)^4\), and row 13 gives \(1/(q+1)^2\). Together the seven rows give
\[(q+1)^4B=q^8+3q^7+8q^6+14q^5+24q^4+17q^3+16q^2+6q+1.\]

\subsection{Marking a totally isotropic simple submodule}
Mark such a module \(I\) of label \(x\) and dimension \(d\). Its opposite quotient has label \(y=\sigma x\). Let \(w\) be the actual label on \(I^\perp/I\) of dimension \(b=23-2d\). The table forces \(x=A,B,E,F\), each rigid. Equal ends require two copies. After removing the ends, no admissible remaining multiset contains \(x\) or \(y\).

\subsection{Marks for a fixed involution}
Let \(E_X=\im N,\ t=\dim E_X=11\), with adjoint denoted by a dagger. Since \(N^\dagger=N,\ N^2=0\), the image is totally isotropic and the kernel its perpendicular. The kernel modulo the image is a nondegenerate line, so \(L=I\cap E_X=I\cap\ker N\). Set \(\ell=\dim L,\ r=d-\ell\). The columns on \(I\) are \((\ell,r)\). Define a nondegenerate Hermitian form on the image by
\[\beta(Nv,Nw)=\langle v,Nw\rangle.\]
This is independent of the lifts and has zero radical by nondegeneracy of the ambient form. Let \(h=\dim(L\cap L^{\perp_\beta})\). Then \(NI\subseteq L\cap L^{\perp_\beta}\), and
\[
 N(I^\perp)=L^{\perp_\beta}.
\]
Self-adjointness gives inclusion and \(\dim(I^\perp\cap\ker N)=23-\dim(I+E_X)\) gives equality. Quotienting further by \(I\cap N(I^\perp)=L\cap L^{\perp_\beta}\) gives rank \(s=t-\ell-h\) in the middle. Its first row is \((b-s,s)\).

Abbreviate \(U_i=|U_i(q)|=q^{\binom i2}\prod_{j=1}^i(q^j-(-1)^j)\), \(G_i=|\GL_i(K)|\). Choose the radical of \(L\), its nondegenerate quotient, the \(r\)-space \(NI\) in the radical and finally a totally isotropic graph. The number of marks is
\[F_X=\frac{U_t}{q^{2h(t-2h)+h^2}G_h U_{\ell-h}U_{t-\ell-h}}\genfrac{[}{]}{0pt}{}{h}{r}_{q^2}q^{2r(t+1-\ell)-r^2}.\tag{12}\]
The first factor counts isotropic \(h\)-spaces and nondegenerate spaces of dimension \(\ell-h\) in the perpendicular quotient. For the last power use a Witt decomposition \(E_X\oplus K\oplus E_X'\). The projection on the opposite end is determined by \(NI\). Lifting by a graph into the middle line and \(E_X/L\) gives \(r(t+1-\ell)\) parameters over \(K\). Since \(NI\) is orthogonal to \(L\) under \(\beta\), all functionals on the projected space are supplied by \(E_X/L\). Once the middle component is fixed, isotropy prescribes a Hermitian matrix of size \(r\). The map \(Z\mapsto Z+Z^\dagger\) is onto by choosing one side off the diagonal and using surjectivity of the quadratic trace on the diagonal. This removes \(r^2\) dimensions over \(k\), without dividing by two.

The unipotent radical of the stabilizing parabolic has order \(J=q^{2db+d^2}\). For columns \((a,c)\), including the identity, the centralizer orders by \cite[Proposition 3.2]{TV} and the linear group formula are
\[
\begin{aligned}
 C_U(a,c)&=q^{a^2-(a-c)^2}U_{a-c}U_c,\\
 C_G(a,c)&=q^{2(a^2+c^2)}\prod_{m\in(a-c,c)}\prod_{i=1}^m(1-q^{-2i}).
\end{aligned}
\]
The product retains both entries even if equal. Count pairs of an involution and a mark by fixing first \(X\), then instead \(I\), and divide out the two Levi class sizes. With the two diagonal actions fixed the actual number of lifts is
\[L_X=F_X\,J\,C_G(x_X)C_U(w_X)/C_U(T_X).\tag{13}\]

\subsection{The two semisimple positions and the product constraint}
For \(Y,P\) all odd-order lifts with fixed Levi projection are conjugate under the radical. Its first quotient consists of \(K\)-matrices from the middle to \(I\). The central layer consists of Hermitian matrices from the opposite end to \(I\). Write
\[D'=\sum_{i=Y,P}(2x_i\cdot w_i+x_i\cdot y_i),\qquad e=\mathbf1_{x=y}.\]
The two summands count the fixed dimensions on these layers. On the centre extend scalars to compute ordinary intertwiners. Fixed points lift by coprime action on the two-group. Before the product constraint there are \(J^2q^{-D'}\) choices.

Fix one lift of \(X\). Solve \(YP^{-1}=X^{-1}\) successively on the two layers. On an additive layer \(V'\), with actions \(a,b'\), the linear image is
\((1-a)V'+a(1-b')V'\).
A functional annihilating it is fixed first by \(a\), hence also by \(b'\). On the first layer the trace pairing from \(K\) to \(k\) identifies the dual cokernel with simultaneous intertwiners, zero since the middle lacks the corresponding factor. On the centre the trace pairing on Hermitian matrices uses multiplication in \(k\) on the diagonal and the extension trace on off-diagonal entries, so is still nondegenerate. Schur's lemma bounds the cokernel dimension by \(e\). Once a first-layer solution is fixed, changing section changes only the constant in the second equation. Thus at most the fraction \(q^e/J\) survives, including the possibility of an empty fibre. We use the no-intertwiner condition only for middle modules that can occur. We then enlarge their mass to the full \(R_w\).

For marked objects the denominator is the order of the parabolic. The Levi orders have been included in the corresponding masses, leaving a further division by \(J\). The linear simple mass on \(I\) is at most \(1/(q^2-1)\). Each marked case thus contributes at most
\[\frac{q+1}{q^2-1}R_w L_X q^{e-D'}.\tag{14}\]
The last column counts orientations.
{\small
\[
\begin{array}{c|r|c|c|c|rr|r}
x&h&w_X&w_Y,w_P&L_X&D'&e&\#\\\hline
A&0&11,10&669\ ,\ 1334433&q^{20}(q-1)&16&1&1\\
A&1&12,9&669\ ,\ 1334433&q^{19}(q^2-1)(q^3+1)&16&1&1\\
B&1&10,9&847\ ,\ 3332233&q^{40}&34&1&1\\
E,F&1&9,8&647\ ,\ 3223322&q^{54}(q-1)&51&0&2\\
E,F&2&10,7&647\ ,\ 3223322&q^{53}(q^2-1)(q^3+1)&51&0&2\\
\end{array}
\]
}
There are five numerical cases and seven labelled contributions. The three-dimensional submodules have seventh-root supports \(\{3,5,6\}\) and \(\{1,2,4\}\). Both directions count. Marking repeatedly only increases the upper bound. Put \(D_0=(q-1)(q+1)^4\). From (9)--(14) the marked bound \(C\) and total are
\[
\begin{aligned}
D_0 C&=3q^{10}+7q^9+11q^8+9q^7+q^6-5q^5+3q^4-2q^3-4q^2,\\
D_0 A_*&=q^{13}+2q^{12}+2q^{11}+6q^{10}+14q^9+14q^8+14q^7\\
 &\qquad +2q^6-14q^5-19q^4-8q^3-2q^2-q.
\end{aligned}
\]
Shift \(4D_0(A_*-B-C)-D_0q^8\) and \(D_0(4q^8-A_*)\) by \(q=8+s\). For coefficients \(c_j\) the new coefficient at \(i\) is \(\sum_{j\ge i}\binom ji8^{j-i}c_j\). Both lists are strictly positive from degree zero through thirteen, with constants \(2\,063\,136\,597\,124\) and \(2\,369\,148\,436\,616\). Let \(N_{\rm abs}\) count absolutely irreducible simultaneous classes of this spectrum under the full unitary group. Then
\[q^8/4<A_*-B-C\le N_{\rm abs}(q)\le A_*<4q^8.\tag{15}\]
At eight the lower bound is \(708415949089/45927\). Appendix~\ref{app:count} collects the finite calculation.

\section{Proper images do not exhaust the classes}
Each class counted in \(N_{\rm abs}\) has a non-self-dual natural module. Lemma~\ref{lem:rec} leaves as proper images only
\[\mathrm{SU}_{23}(2^j),\qquad j\mid f,\quad 3\mid j,\quad j<f.\]
Here \(j\mid f\) follows from the trace \(v+19\), whereas \(3\mid j\) follows from the pair of multiplicity-four roots. Since \(f\) is odd, \(j\equiv3\pmod6\) and \(j\le f/3\). The roots in the original ordering already lie in the smaller matrix field. Each geometric class there gives at most one full unitary orbit here by the intertwiner and norm argument of Section~\ref{sec:mass}. The natural embeddings are covered by conjugacy, and twists and duality preserve the smaller standard group as a set. We may overcount classes that occur at several parameters. By (15) the total cost is at most
\[4\sum_{1\le j\le f/3}2^{8j}<5q^{8/3}<q^8/4.\]
At least one class generates. For \(q=8\) there is no eligible proper \(j\), so the number of generating classes is at least
\[\left\lceil\frac{708415949089}{45927}\right\rceil=15424826.\]

Conversely take one such pair and extend scalars to the unitary space for \(q=512\). The 512th power on \(\F_{64}\) is still the eighth power, so the form, local data and absolute irreducibility persist. The generated group remains \(\SU_{23}(8)\). This justifies retaining the proper-image term even after excluding reducible solutions.

This proves Theorem~\ref{thm:mass}. The exclusions of Section~\ref{sec:neg}, the strict construction of Section~\ref{sec:strict} and the count just completed prove Theorem~\ref{thm:main} by projection.

\appendix
\section{Coefficients of the eight-dimensional pencil}\label{app:pencil}
Use the eighteen-bit encoding of Section~\ref{sec:lifts}. The following are upper triangles in increasing order of the power of \(t\). Row \(j\) has \(9-j\) entries, starting on the diagonal. Complete by \(B_i(s,r)=B_i(r,s)^{512}\) for \(s>r\). All diagonal entries are fixed by the 512th power.
{\small
\begin{verbatim}
B0
101445 237815 177841 155913 42260 181852 247866 89209
117970 184812 10699 106557 176014 4654 182851
145298 114325 215586 217122 228729 128613
52170 143006 202827 137471 12196
52170 247046 134516 152271
156123 120262 12993
158629 180417
106335
B1
244235 54371 102712 84262 255804 881 72679 69648
145449 40706 54554 145717 211778 2870 228375
54967 165658 112325 85631 117787 201799
54966 213773 206916 42465 128897
68795 214510 169336 218510
226308 128075 245357
116397 217963
225728
\end{verbatim}
\newpage
\begin{verbatim}
B2
54966 76811 53202 43434 80798 115288 205920 177630
229286 240474 161499 168676 172940 236170 202856
51735 241485 156844 195772 66715 199617
244694 57731 15438 106557 156684
6329 250583 136876 134302
56521 245308 245430
258367 160714
145299
B3
194624 231892 209238 233373 104479 231948 151542 158567
193086 72825 35709 81149 157405 235498 246932
23606 3867 97403 102718 253789 132828
143094 202626 98982 208216 66186
145298 32947 13488 155772
34022 147854 188357
476 227789
162146
B4
222915 0 40031 127715 0 0 244235 0
226777 66950 168556 125611 147585 0 199019
72293 33839 235070 76686 3441 38073
161983 108832 231948 113602 158567
207914 227999 0 130757
177013 0 115889
50289 0
36505
B5
0 0 56520 222915 0 0 0 0
0 0 0 0 0 0 0
160449 218015 0 0 228986 0
50605 0 0 244235 0
0 0 0 0
0 0 0
0 0
0
B6
0 0 0 0 0 0 0 0
0 0 0 0 0 0 0
238258 56520 0 0 0 0
222915 0 0 0 0
0 0 0 0
0 0 0
0 0
0
\end{verbatim}
}
Add bitwise in characteristic two and reduce products by \(T^{18}=T^5+T^2+T+1\). First check the orders of the generator and the three roots. Then use the minor recurrence of Section~\ref{sec:lifts} for the four rank bounds and the trace identity. Only afterwards specialize \(t=0\) and verify the quotient formulas of Section~\ref{sec:three}. A check at a single parameter would not prove the polynomial identities.

\section{A finite calculation of the unitary masses}\label{app:count}
The following algorithm uses rational functions in \(q\) and an extra formal variable \(t\) for split polynomials. It does not enumerate elements of the finite groups.

\subsection{Split coefficients}
Use the support of Section~\ref{sec:plans}. Concatenate three vectors, with two labelled first slots and last row starting at exponent zero. Write \(m_1,m_2,m_3\) for multiplicities per nontrivial inverse pair in the last row. For \(-m_i\le\delta_i\le m_i\) replace these pairs by \(m_i+\delta_i,m_i-\delta_i\), keeping the other positions, to get \(b(\delta)\). If the first two rows and the identity slot of the last row are all even, also halve these six entries and replace each inverse pair by \(j_i,m_i-j_i\), \(0\le j_i\le m_i\), to get \(c(j)\). In this second sum keep only
\[\sum_{i=1}^3 i(2j_i-m_i)\equiv0\pmod7.\]
For each split table use Section~\ref{sec:cut}. Only at this stage may negative defect be set to zero. Sort within rows for caching the nonnegative shapes. Including the reference calculations there are 89 shapes.

\subsection{Signed assembly}
Equations (10)--(11) and the two-cycle substitution give
\[\begin{aligned}W_a={}&\frac{1}{q+1}\sum_\delta (-1)^{\delta_1+\delta_2+\delta_3}Q^{H(b(\delta))}G_{b(\delta)}(Q)\\ &+\frac{(-1)^{m_1+m_2+m_3}}{2(q^2-1)}\sum_{j}(q^2)^{H(c(j))}G_{c(j)}(q^2).\end{aligned}\]
The second sum is empty if parity fails. Keep labels in the sums and weights even when polynomial lookup uses a sorted key. Start with \(E_0=1\). In order of increasing dimension, over all 237 ordered states compute
\[E_a=\sum_{b+c=a,\ b\ne0}\frac{n_b}{n_a}W_b E_c,\qquad J_a=Q^{-H(a)}E_a.\]
For each fixed pair of last rows solve (9) in increasing second column. Lower ranks required outside the support have mass zero, as any realization reattached to the complement would enter the enumeration in Section~\ref{sec:plans}. Do not divide by two merely because two labels agree.

\subsection{The deductions}
For the seven proper rows permitted without isotropic submodules, apply Section~\ref{sec:reducible}. For the five marked cases multiply (14) by the final column. At eight the checks are
\[\begin{aligned}45927A_*&=712960360312,&6561B&=25732657,\\45927C&=4364282624,&45927(A_*-B-C)&=708415949089.\end{aligned}\]
For all parameters use the integral polynomials of Section~\ref{sec:reducible} and the indicated binomial shift. The check at eight alone would give no such uniform inequality.

\section*{Computational data}
The two coefficient lists, seven matrices, constituent tables and finite algorithms are given in the paper. The accompanying computational supplement includes checks over the two coefficient fields, split coefficients and a rational-function calculation for the signed inversion. It is separate from the typesetting source. The construction using a line bundle proves existence without computing a rational divisor for every parameter.

\section*{AI assistance}
OpenAI Codex assisted with mathematical exploration, proof development, code, checks, and preparation of the English text.

\end{document}